\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Viterbo's Inequality Survives for the Ekeland--Hofer--Zehnder Capacity of Every Stretched or Skewed Cube},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Viterbo's inequality for linear images of a cube]{Viterbo's Inequality Survives for the Ekeland--Hofer--Zehnder Capacity of Every Stretched or Skewed Cube}
\author{Dave Goel}

\newcommand{\R}{\mathbb R}
\newcommand{\capEHZ}{c_{\mathrm{EHZ}}}
\newcommand{\ratio}{\mathcal R}
\newcommand{\prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\trans}{^{\mathsf T}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25672656}{December 27, 2026, 01:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NGLFH.FHBVK}{mathpreprints.org/NGLFH.FHBVK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For a convex body in $\mathbb{R}^{2n}$, Viterbo's inequality says that the $n$th power of a normalized symplectic capacity is at most $n!$ times the volume.
For the Ekeland--Hofer--Zehnder capacity it fails for general convex bodies, and for centrally symmetric ones it is an open question.
We prove it for this capacity and every invertible linear image of a cube, in every even dimension and in every position relative to the symplectic form.
In dimension four, equality holds exactly for the product of a centered square and its polar in conjugate planes, up to translation, dilation and linear symplectic maps.
In all higher even dimensions the inequality is strict.
We also treat centrally symmetric polytopes in $\mathbb{R}^{2n}$ with at most $\exp(a\sqrt n)$ pairs of opposite facets, for any fixed $a$ with $0<a<\pi/\sqrt{21}$.
For all sufficiently large $n$, the $n$th power of their capacity is at most $e^{-\delta n}n!$ times the volume, where $\delta>0$ depends only on $a$.
The proof tests Haim-Kislev's formula for the capacity of a polytope on three pairs of opposite facets at a time, and a count on six indices then controls the mean square of the symplectic pairings of the facet normals.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NGLFH.FHBVK}{mathpreprints.org/NGLFH.FHBVK} and \href{https://github.com/david44hello/paper_viterbo_inequality_parallelotopes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 01:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25672656}{doi:10.5281/zenodo.25672656} (latest \href{https://doi.org/10.5281/zenodo.25672655}{25672655}) \textperiodcentered{} \href{https://github.com/david44hello/paper_viterbo_inequality_parallelotopes/tree/v1}{GitHub v1}
\item \textbf{2026-12-28, 02:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25703079}{doi:10.5281/zenodo.25703079} \textperiodcentered{} \href{https://github.com/david44hello/paper_viterbo_inequality_parallelotopes/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_viterbo_inequality_parallelotopes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Symplectic capacities measure the symplectic size of a set. We write the points of $\R^{2n}$ as $(q,p)$ with $q,p\in\R^n$
and use the standard symplectic form $\omega=\sum_{k=1}^n dq_k\wedge dp_k$. The Ekeland--Hofer--Zehnder capacity $\capEHZ(K)$ of a convex body
$K\subset\R^{2n}$ is the least action of a closed characteristic on its boundary, see \cite{HK} for the definition when the boundary is not smooth.
It is normalized so that the Euclidean unit ball has capacity $\pi$. Put
\[
 \ratio(K)=\frac{\capEHZ(K)^n}{n!\,\vol_{2n}(K)},
\]
which is $1$ for the ball. The weak form of a conjecture of Viterbo \cite{Vit} says for this capacity that $\ratio(K)\le1$ for every convex body.
This is false in general. Haim-Kislev and Ostrover \cite{HKO} gave a counterexample in dimension four, a product of two
pentagons. It is not centrally symmetric, and they asked whether the conjecture holds for all centrally symmetric convex bodies
\cite[Question~1]{HKO}. We study this question for the capacity $\capEHZ$, and we prove $\ratio(K)\le1$ for all linear images of a cube and,
in high dimension, for all centrally symmetric polytopes with few facets.
Here a convex body is centrally symmetric if it is invariant under the reflection in some point.

A \emph{parallelotope} is a translate of an invertible linear image of the cube $[-1,1]^{2n}$.
We allow arbitrary relative positions of its facet normals and the symplectic form.

\begin{theorem}\label{thm:parallel}
Let $K$ be a full-dimensional parallelotope in $\R^{2n}$.
\begin{enumerate}[label=\textup{(\alph*)},beginpenalty=10000]
\item For $n=1$, $\ratio(K)=1$.
\item For $n=2$, $\ratio(K)\le1$. Equality holds exactly when $K$ is the image of $Q\times Q^\circ$ under a composition of a translation,
a positive dilation and a linear symplectic map. Here $Q=[-1,1]^2$ lies in the plane of $q=(q_1,q_2)$, and
$Q^\circ=\{p:|p_1|+|p_2|\le1\}$ is its polar in the conjugate plane of $p=(p_1,p_2)$.
\item For $n\ge3$,
\[
 \ratio(K)\le B_n=\frac{1}{n!}\left(\frac{21(2n-1)}{32}\right)^{n/2}<1.
\]
\end{enumerate}
\end{theorem}

Our second result uses the number of pairs of opposite facets. All logarithms are natural.

\begin{theorem}\label{thm:facets}
Let $K\subset\R^{2n}$ be a full-dimensional centrally symmetric polytope
with $m$ pairs of opposite facets, $n\ge2$. Then
\begin{align}
 \ratio(K)&\le\frac{1}{n!}
 \left(\frac{21m(m-1)}{64n}\right)^{n/2}
 \qquad\text{if }m\ge6, \label{eq:section}\\
 \ratio(K)&\le 2\left[\frac{\sqrt{21n}}{\pi}
 \left(1-(2m)^{-1/(n-1)}\right)\right]^n . \label{eq:sphere}
\end{align}
\end{theorem}

Since $m\ge2n$, the condition $m\ge6$ excludes only polytopes in dimension four with four or five pairs of opposite facets.

\begin{corollary}\label{cor:asymptotic}
For any sequence of such polytopes $K_n$ with $m_n$ pairs of opposite facets in $\R^{2n}$,
\[
 \limsup_{n\to\infty}\ratio(K_n)^{1/n}
 \le \frac{\sqrt{21}}{\pi}\limsup_{n\to\infty}\frac{\log m_n}{\sqrt n}.
\]
In particular, $\ratio(K_n)<1$ for all sufficiently large $n$ if $\limsup_{n\to\infty}(\log m_n)/\sqrt n<\pi/\sqrt{21}$.
Moreover, for every fixed $a$ with $0<a<\pi/\sqrt{21}$ there are $\delta_a>0$ and $n_a$ such that
$\ratio(K)\le e^{-\delta_a n}$ for all $n\ge n_a$ and all such polytopes $K\subset\R^{2n}$ with at most $\exp(a\sqrt n)$ pairs of opposite facets.
\end{corollary}

\begin{proof}
Use $1-e^{-x}\le x$ for $x=\log(2m_n)/(n-1)$ in \eqref{eq:sphere}.
If $m\le\exp(a\sqrt n)$, this gives
\[
 \ratio(K)^{1/n}\le 2^{1/n}\,\frac{\sqrt{21}}{\pi}\,\frac{n}{n-1}\left(a+\frac{\log2}{\sqrt n}\right),
\]
and the right side tends to $a\sqrt{21}/\pi<1$.
\end{proof}

The idea of the proof is as follows. A formula of Haim-Kislev \cite[Corollary~1.2]{HK} writes the reciprocal of $\capEHZ(K)$ as the maximum of a weighted sum of the symplectic
pairings of the facet normals. We apply it directly to the facet normals. To obtain upper bounds for the capacity, we test it on weights that are supported on two or three pairs of facets.
This bounds the squares of the pairings (Lemma~\ref{lem:triple}), and a count on six indices improves the bound for their mean (Lemma~\ref{lem:six}).
For a parallelotope, $\ratio(K)=\sqrt{\det A}/n!$ with the matrix $A$ of normalized pairings, and the inequality between arithmetic and geometric means
bounds the determinant in terms of the mean squared pairing. For more facets we also need a lower bound for the volume. For \eqref{eq:section} it comes from Vaaler's theorem on sections of the cube \cite{Vaa}.
For \eqref{eq:sphere} we choose weights on the facets that maximize a determinant and estimate the volume by a union bound on the sphere.

During the preparation and submission of this manuscript, we learned that Balitskiy, Mitrofanov and Polyanskii \cite[Theorem~1.2]{BMP}
and Tang and Zhang \cite[Theorem~2.3 and Corollary~2.4]{TZ} had also proved the inequality for certain products of convex bodies in conjugate Lagrangian subspaces,
and that Chaidez and Tanny \cite[Theorem~8]{CT} and Chen \cite[Corollary~2]{Chen} had proved it for four-dimensional convex bodies with additional symmetries.
Our proof uses none of their results and follows a different route.
For parallelotopes this paper goes farther, since it needs neither a product structure nor any symmetry beyond the central one. Their facets may lie in any position
relative to the symplectic form, in every even dimension, and in dimension four we determine precisely which parallelotopes give equality.

In detail, Balitskiy, Mitrofanov and Polyanskii consider products of two planar convex bodies, one of which is a quadrilateral or an affinely regular hexagon,
and they also describe the cases of equality \cite[\S5.2]{BMP}. Their result covers, in particular, the products of two parallelograms in conjugate planes.
Tang and Zhang consider products of any two centrally symmetric convex bodies in conjugate Lagrangian subspaces, in every dimension,
and they prove more for them, namely that all normalized symplectic capacities agree, which implies the inequality.
For $n\ge2$, a general parallelotope is not a product of this kind in any linear symplectic coordinates.
Indeed, the facet normals of such a product fall into two groups, and within each group the symplectic pairing of any two normals vanishes.
By contrast, any two distinct members of a generic basis of $\R^{2n}$ have a nonzero pairing, since each vanishing
condition is a proper polynomial equation.

In dimension four, Chaidez and Tanny proved the inequality for convex bodies with quaternionic symmetry. For bodies that are invariant
under multiplication by $i$ they reduced it to a systolic inequality for Finsler metrics on the projective plane \cite[Theorem~10]{CT}, which Chen proved.

The example of equality in Theorem~\ref{thm:parallel} is known. Artstein-Avidan, Karasev and Ostrover \cite[Theorem~1.7]{AKO} proved that
$L\times L^\circ\subset\R^n\times\R^n$ has capacity $4$ for every convex body $L=-L$, and $Q\times Q^\circ$ has volume $8$. Oganesyan \cite[pp.~4--6]{Oga} found the example
in another form. For cubes in which one of the two Lagrangian factors is rotated by a normalized Hadamard matrix,
Oganesyan computed the capacity as a limit of the capacities of rotated $L_p$-ellipsoids. In dimension four this rotates one square by $\pi/4$, which gives a dilate of the polar of the other square,
and the symplectic map $(q,p)\mapsto(tq,t^{-1}p)$ balances the relative dilation of the two factors.
We prove that, up to the maps in Theorem~\ref{thm:parallel}, this is the only parallelotope with equality in dimension four.

All estimates below concern $\capEHZ$ only. Whether $\ratio(K)\le1$ holds for all centrally symmetric convex bodies remains open.

\section{A bound from three normals}

After translation write
\[
 K=\{x\in\R^{2n}:|\langle y_i,x\rangle|\le1,\ 1\le i\le m\},
 \qquad Y=(y_1,\ldots,y_m).
\]
Here each inequality specifies one pair of facets. The columns span
$\R^{2n}$ since $K$ is bounded. Let $\omega(u,v)=u\trans Jv$ with
$J=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)$.
Set
\[
 S=\capEHZ(K)^{-1},\qquad W=Y\trans JY,\qquad A=W/(4S).
\]
By \cite[Corollary 1.2]{HK},
\begin{equation}\label{eq:HK}
 S=\max_{\tau,\sigma,\alpha}\ \sum_{p<q}
 \alpha_{\tau(p)}\alpha_{\tau(q)}
 \sigma_{\tau(p)}\sigma_{\tau(q)}W_{\tau(p),\tau(q)},
\end{equation}
where $\tau$ runs through permutations, $\sigma_i=\pm1$ and
$\alpha_i\ge0$ with $\sum_i\alpha_i=1$.
Indeed the unit normals are $y_i/|y_i|$, with heights $1/|y_i|$.
The substitution $\beta_i=\sigma_i\alpha_i|y_i|/2$ in that corollary
cancels the factor four in the reciprocal. Reversing the order exchanges
the two conventions for the orientation of the sum.

\begin{lemma}\label{lem:triple}
Each $|A_{ij}|\le1$. For any three indices the sum of the squares
of their three pairings in $A$ is at most $2$, with equality only when
the absolute values are $1,1,0$ in some order. Their absolute values
also have sum at most $9/4$.
\end{lemma}
\begin{proof}
The maximum in \eqref{eq:HK} with $A$ in place of $W$ is $1/4$.
Two weights of $1/2$ give the pair bound, which also settles triples
with repeated indices. On three distinct indices the absolute values
can be realized simultaneously. Put one vertex first and choose the
signs of the other two to make both terms involving the first nonnegative.
Order the last two to make their mutual term nonnegative as well.

Write the magnitudes as $a\ge b\ge c$. Three equal weights give
$a+b+c\le9/4$. Give weight $1/2$ to the common endpoint of the edges
of magnitudes $a,b$ and $1/4$ to each other vertex. Then
$2(a+b)+c\le4$. If $c<1/2$,
\[
 a^2+b^2+c^2\le a+b+c^2\le2-c/2+c^2\le2,
\]
with equality requiring $c=0$ and $a=b=1$.
For $c\ge1/2$ use $x^2\le3x/2-1/2$ on $[1/2,1]$ to obtain
$a^2+b^2+c^2\le15/8$.
\end{proof}

\begin{lemma}\label{lem:six}
For any list of six indices $i_1,\dots,i_6$, allowing repetitions, the average of
$|A_{i_ui_v}|^2$ over the fifteen pairs of positions $u<v$ is at most $21/32$.
Consequently
\begin{align}
 \sum_{i<j}|A_{ij}|^2&\le\frac{21}{32}\binom{m}{2}
                  &&(m\ge6), \label{eq:unweighted}\\
 \sum_{i,j} p_i p_j |A_{ij}|^2&\le\frac{21}{32}
                  &&\text{for every probability vector }p=(p_1,\ldots,p_m). \label{eq:weighted}
\end{align}
\end{lemma}
\begin{proof}
Color an edge of the six positions red if its magnitude is greater
than $3/4$ and blue otherwise. At a vertex of red degree $r$ there are
$r(5-r)\le6$ incident pairs of different colors. Each mixed triangle
is counted at two vertices, so at most eighteen of the twenty triangles
are mixed. Lemma~\ref{lem:triple} rules out a red triangle. At least two
triangles are therefore blue, each contributing at most $27/16$ to the
sum of squares. The other eighteen contribute at most two each.
Every edge occurs four times, giving an average of at most
\[
 \frac{18\cdot2+2\cdot27/16}{4\cdot15}=\frac{21}{32}.
\]
For \eqref{eq:unweighted} sample six indices uniformly without replacement.
For \eqref{eq:weighted} sample independently with law $p$. In each case
take the expectation of the average over the fifteen pairs.
\end{proof}

\section{Parallelotopes and sections of the cube}

For a real $2n$ by $2n$ matrix $D$ write $\|D\|_{\mathrm F}$ for its
Frobenius norm. By the arithmetic--geometric mean inequality for the
squared singular values,
\begin{equation}\label{eq:det}
 \sqrt{|\det D|}\le
 \left(\frac{\|D\|_{\mathrm F}^2}{2n}\right)^{n/2}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:parallel}]
Here $m=2n$. We have $\vol_{2n}(K)=4^n/|\det Y|$ and
$\det W=(\det Y)^2$, hence
\[
 \ratio(K)=\frac{\sqrt{\det A}}{n!}.
\]
For $n=1$, \eqref{eq:HK} gives $S=|W_{12}|/4$ and the result follows.
For $n=2$ sum Lemma~\ref{lem:triple} over the four triples.
Each edge is counted twice, so $\sum_{i<j}|A_{ij}|^2\le4$.
Thus $\|A\|_{\mathrm F}^2\le8$ and \eqref{eq:det} proves the inequality.

Equality requires a zero edge and two unit edges in each triangle.
There are exactly two zero edges, which cannot meet.
After relabeling, $A$ has two zero diagonal blocks of size two.
Its upper right block is a nonsingular sign matrix.
After changing signs of the normals it equals
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
This is exactly the block of cross pairings for the normal matrix $Y_0$
of $K_0=Q\times Q^\circ$, with coordinate normals in the first plane
and $(1,1),(1,-1)$ in the second. Thus $Y_0\trans JY_0=A$ and
\[
 T=(4S)^{-1/2}YY_0^{-1},\qquad T\trans JT=J,\qquad
 K=(4S)^{-1/2}T^{-\mathsf T}K_0.
\]
The inverse transpose of $T$ is symplectic, so $K$ is an image of $K_0$ as claimed.
Conversely for $K_0$ the sum in \eqref{eq:HK} is at most the product
of the weights of the two groups, at most $1/4$, attained by one cross
pair. Its capacity is four and its volume eight. The ratio is invariant
under the transformations in the theorem.

For $n\ge3$, applying \eqref{eq:det} to $A$ and using
\eqref{eq:unweighted} proves the bound by $B_n$. We have $B_3<1$
since $105^3<36\cdot32^3$. For $n\ge3$,
\[
 \frac{B_{n+1}}{B_n}
 =\frac{\sqrt{21(2n+1)/32}}{n+1}
 \left(1+\frac{2}{2n-1}\right)^{n/2}
 \le\sqrt{\frac{147}{512}}\,e^{3/5}<1.
\]
Indeed $\sqrt{2n+1}/(n+1)$ and $n/(2n-1)$ are decreasing.
The exponential series from degree three on is bounded by a geometric
series of ratio $3/20$, giving $e^{3/5}<11/6$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:section}]
Let $H=YY\trans$. The map $Y\trans$ takes $K$ onto a central
$2n$-dimensional section of $[-1,1]^m$, with volume multiplier
$\sqrt{\det H}$. By Vaaler's theorem \cite[Corollary, p.~544]{Vaa},
\[
 \vol_{2n}(K)\sqrt{\det H}\ge4^n.
\]
Set $D=H^{1/2}JH^{1/2}/(4S)$. Then
$\ratio(K)\le\sqrt{\det D}/n!$.
Writing $U=H^{-1/2}Y$ gives $UU\trans=I$ and $A=U\trans D U$,
so $\|D\|_{\mathrm F}^2=\|A\|_{\mathrm F}^2$.
Equations \eqref{eq:unweighted} and \eqref{eq:det} give \eqref{eq:section}.
\end{proof}

\section{An estimate that is logarithmic in the number of facets}

\begin{proof}[Proof of \eqref{eq:sphere}]
Choose a probability vector $p$ maximizing $\det H$ for
\[
 H=Y\diag(p)Y\trans=\sum_i p_i y_i y_i\trans .
\]
A maximizer $p$ exists by compactness, and its matrix $H$ is positive definite,
since uniform weights give a positive determinant.
The one-sided derivative of $\log\det H$ towards the weight vector
concentrated at $i$ satisfies
\[
 0\ge \tr\big(H^{-1}(y_i y_i\trans-H)\big)
 = |H^{-1/2}y_i|^2-2n .
\]
Put $D=H^{1/2}JH^{1/2}/(4S)$ as before. Now
$U=H^{-1/2}Y\diag(\sqrt{p_i})$ satisfies $UU\trans=I$ and
$(U\trans D U)_{ij}=\sqrt{p_i p_j}\,A_{ij}$. Therefore
\[
 \|D\|_{\mathrm F}^2=\sum_{i,j}p_ip_j|A_{ij}|^2\le\frac{21}{32},
 \qquad
 \frac{\sqrt{\det H}}{(4S)^n}=\sqrt{\det D}
 \le\left(\frac{21}{64n}\right)^{n/2}
\]
by \eqref{eq:weighted} and \eqref{eq:det}.

To bound the volume of $H^{1/2}K$, let $\theta$ be uniform on
the unit sphere of $\R^{2n}$. For any unit vector $u$ and $0<s<1$,
\[
 \prob\{|\langle\theta,u\rangle|^2>s\}
 \le\prob\{\theta_1^2+\theta_2^2>s\}=(1-s)^{n-1}.
\]
Indeed, generate the direction by normalizing a standard Gaussian.
The sums of squares in the $n$ disjoint coordinate pairs, divided
by two, are independent mean-one exponentials. Conditional on the
last $n-1$ exponentials having sum $Z$, the required probability
is $\exp(-sZ/(1-s))$, whose mean is $(1-s)^{n-1}$.

Take $s=1-(2m)^{-1/(n-1)}$. By the union bound and the length
estimate above, with probability at least $1/2$ all $m$ inequalities
\[
 |\langle\theta,H^{-1/2}y_i\rangle|\le\sqrt{2ns}
\]
hold. In these directions $H^{1/2}K$ contains the radial segment
of length $(2ns)^{-1/2}$. Polar integration gives
\[
 \sqrt{\det H}\,\vol_{2n}(K)\ge
 \frac{\pi^n}{2n!(2ns)^n}.
\]
Combining the two determinant estimates yields
\[
 \ratio(K)\le 2\left(\frac{8ns}{\pi}\right)^n
             \frac{\sqrt{\det H}}{(4S)^n}
 \le 2\left(\frac{\sqrt{21n}}{\pi}\,s\right)^n . \qedhere
\]
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}